\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.129cm,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{navy}{RGB}{15,57,152}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,linktoc=all,
pdftitle={Signed sums and pointwise liftings of L1 modulo H1 zero},
pdfauthor={Ziming Wang},
pdfsubject={Hardy space quotients, Rademacher moments and weak summability}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\abs}[1]{\left|#1\right|}
\allowdisplaybreaks[1]
\title{\bfseries Signed sums and pointwise liftings of $L^1/H^1_0$}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
No fixed right inverse of $L^1(\mathbb T)\to L^1(\mathbb T)/H^1_0$ can bound
the maximum norm of signed sums by a constant times that of the inputs. This answers
the question about minimum-norm representatives in Remark~13 of the manuscript
curated by Ivanisvili~\cite{PI}. For any bounded right inverse the largest ratio on
$n$ terms has order $\sqrt n$. For the minimum-norm lifting the corresponding ratio
of $s$-th Rademacher means has order $\sqrt{\min(s,n)}$ for $1\le s\le\infty$.
We also construct, for each right inverse, an unconditionally convergent series
whose lifted partial sums are unbounded.
\end{abstract}
\begingroup
\small
\linespread{0.95}\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}

Let $Q:L^1(\T)\to X=L^1(\T)/H^1_0$ be the quotient map, where $\T$ carries
normalized Haar measure $m$ and
$$
 H^1_0=\{f\in L^1(\T):\widehat f(k)=0\text{ for }k\le0\},
 \quad \widehat f(k)=\int_{\T} f(z)z^{-k}\,dm(z).
$$
A lifting $S:X\to L^1(\T)$ assigns a representative to each coset, so that $QS=I_X$.
The choice $Sx$ is fixed whenever $x$ occurs in a sum. We call such a choice
pointwise and make no assumption of linearity, continuity or measurability.
A lifting is bounded with constant $K$ if $\|Sx\|_1\le K\|x\|$ for all $x\in X$.

For a tuple $x=(x_1,\ldots,x_n)$ in a Banach space write
$$
 R_s(x)=\left(\E\norm{\sum_{j=1}^n\eps_jx_j}^s\right)^{1/s}
 \quad(1\le s<\infty),\quad
 R_\infty(x)=\max_{\eps_j=\pm1}\norm{\sum_{j=1}^n\eps_jx_j},
$$
where the $\eps_j$ are independent symmetric signs. Bourgain proved that for every
$x\in X^n$ there are representatives $Qg_j=x_j$ such that
\begin{equation}\label{eq:bourgain}
 R_\infty(g)\le C R_\infty(x)
\end{equation}
with an absolute constant~\cite[Theorem~0.2, p.~5]{Bo}. He also obtained
$R_1(g)\le C R_1(x)$ for a possibly different choice~\cite[p.~40]{Bo}.
In both results the choice of each $g_j$ may depend on all the $x_k$.

There is a distinguished pointwise lifting $\sigma$. Each $x$ has a unique
representative $\sigma x$ of norm $\|x\|$~\cite[p.~3]{Bo}. Writing
$Sx=(Sx_j)_{j=1}^n$ for tuples, Bourgain asked in Remark~(2) after
Corollary~4.4 of~\cite[p.~40]{Bo} whether $R_1(\sigma x)\le C R_1(x)$.
The manuscript curated by Ivanisvili~\cite[Theorem~1]{PI} gives an affirmative
proof. Its Remark~14(i) records the corresponding bound at each fixed finite
moment, with a constant depending on the moment order. Remark~13 asks whether
one can take $g=\sigma x$ in~\eqref{eq:bourgain}.

\subsection{Main results}

For $n\ge1$ and $1\le s\le\infty$ let
$$
 K_s(S,n)=\sup_{x\in X^n,\ x\ne0}\frac{R_s(Sx)}{R_s(x)}.
$$
The denominator is positive since $x_j=\E[\eps_j\sum_k\eps_kx_k]$.
We take $\min(s,n)=n$ when $s=\infty$.

\begin{theorem}\label{th:strong}
Every lifting bounded with constant $K$ satisfies
\begin{equation}\label{eq:maximum}
 c_K\sqrt n\le K_\infty(S,n)\le CK\sqrt n .
\end{equation}
For the minimum-norm lifting one has
\begin{equation}\label{eq:moments}
 K_s(\sigma,n)\sim\sqrt{\min(s,n)}
 \quad(1\le s\le\infty).
\end{equation}
The constants in~\eqref{eq:moments} are absolute.
\end{theorem}

Thus Remark~13 of~\cite{PI} has a negative answer. In fact, if a single lifting
worked in~\eqref{eq:bourgain} for every tuple, the one-term inequality would
make it bounded, contradicting~\eqref{eq:maximum}. The same obstruction
persists for series even without a quantitative estimate.

\begin{theorem}\label{th:series}
For each lifting $S$ there is an unconditionally convergent series $\sum_j x_j$
in $X$ with
$$
 \sup_{N\ge1}\norm{\sum_{j=1}^N Sx_j}_1=\infty .
$$
\end{theorem}

To measure the effect on weak summability, define for tuples in a Banach space $Y$
$$
 w_p(x)=\sup_{\ell\in Y^*,\,\|\ell\|\le1}
 \|(\ell(x_j))_{j=1}^n\|_{\ell^p_n},\quad 1\le p\le\infty .
$$

\begin{theorem}\label{th:weak}
For every lifting bounded with constant $K$ one has
\begin{equation}\label{eq:weak}
 \sup_{x\in X^n,\ x\ne0}\frac{w_s(Sx)}{w_p(x)}
 \sim_K n^{(1/s-(1/p-1/2)_+)_+},\quad 1\le p,s\le\infty ,
\end{equation}
where $a_+=\max(a,0)$ and $1/\infty=0$. The constants are uniform in $n,p,s$.
\end{theorem}

A three-term polynomial already explains the failure for $\sigma$. Set
$$
 f_j=z^{-2j}\left(1+\frac{z^{2j+1}+z^{-2j-1}}2\right)
 =z^{-2j}+\frac z2+\frac{z^{-4j-1}}2,\quad x_j=Q f_j,\quad 1\le j\le n .
$$
Since $z^{2j}f_j$ is nonnegative of integral one and $z^{2j}$ annihilates $H^1_0$,
we have $\|x_j\|=\|f_j\|_1=1$. Minimality forces $z^{2j}g$ to be nonnegative
for any other minimum representative $g$. The real function $z^{2j}(g-f_j)$
belongs to $H^1_0$ and hence vanishes by Fourier symmetry. Thus $f_j=\sigma x_j$.
Deleting $z/2$ leaves pairwise disjoint negative spectra, since the two sets of
indices have opposite parity. Orthogonality and the coefficient at $1$ give
$$
 R_\infty(x)\le\sqrt{5n/4},\quad
 R_\infty(\sigma x)\ge n/2,\quad K_\infty(\sigma,n)\ge\sqrt{n/5}.
$$

An arbitrary bounded lifting might delete that same term. We therefore give each
coset several positive frequencies at which a large coefficient can occur.
A bounded sine sum forces at least one of them to have large real part. We arrange
the candidates so that, after $S$ has acted on all of them, many outputs share a
single such frequency while the inputs still have disjoint negative spectra.

\subsection{Organization}

Section~\ref{sec:common} constructs the common frequency.
Section~\ref{sec:joint} proves the joint lifting estimate used for the upper bounds.
Section~\ref{sec:consequences} treats maxima, weak norms and series.
Section~\ref{sec:mean} gives the square function comparison from~\cite{PI}.
Section~\ref{sec:moments} determines the moment growth and exhibits a bounded
homogeneous lifting with a different first moment.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item Spaces are complex. In the pairing $\int_{\T}fu\,dm$ the annihilator of $H^1_0$
is $H^\infty$, the bounded functions whose negative Fourier coefficients vanish.
This follows by testing on $z^k$ for $k\ge1$ and using the $L^1$ convergence of
Fej\'er means. Thus $X^*=H^\infty$ isometrically.
\item Sequence norms use counting measure, whereas the sign cube has probability
measure. We write $|g|=(\sum_j|g_j|^2)^{1/2}$ for vectors of functions.
\item We write $A\lesssim B$ if $A\le CB$ for an absolute constant $C$, and
$A\sim B$ if also $B\lesssim A$. A subscript $K$ allows dependence only on $K$.
\end{itemize}

\section{Forcing a common positive frequency}\label{sec:common}
\subsection{A test for the positive Fourier coefficients}

We first work on a sphere. This allows the radius to vary from block to
block in Theorem~\ref{th:series} without any homogeneity assumption on $S$.

\begin{proposition}\label{pr:common}
Let $\delta>0$ and suppose a lifting $S$ satisfies
$\|Sx\|_1\le K\delta$ whenever $\|x\|=\delta$.
For every $n\ge1$ there are distinct $x_1,\ldots,x_n$ of norm $\delta$
in $X$ and an integer $r>0$ such that
\begin{align}
  \norm{\sum_{j=1}^n a_j x_j}
     &\le \sqrt{M+1}\,\delta\norm{a}_{\ell^2_n}
                           &&(a\in\C^n),\label{eq:upper}\\
  \Rea\widehat{Sx_j}(r)&>\delta/2
                           &&(1\le j\le n).\label{eq:lower}
\end{align}
Here $M$ is a positive integer depending only on $K$. Each $x_j$ has a
trigonometric polynomial representative of degree at most $C_K n^M$,
and $r\le C_K n^M$.
\end{proposition}

For integers $0<u<d$ consider the shifted Fej\'er kernel
\begin{equation}\label{eq:fejer}
 f_{u,d}(z)=\delta z^{-u}F_M(z^d),
 \quad F_M(z)=\sum_{k=-M}^M\left(1-\frac{|k|}{M+1}\right)z^k
            =\frac1{M+1}\abs{\sum_{k=0}^M z^k}^2 .
\end{equation}
Since $z^u$ annihilates $H^1_0$ and $z^u f_{u,d}$ is nonnegative with integral
$\delta$, we have $\|Qf_{u,d}\|=\|f_{u,d}\|_1=\delta$.
The Fourier coefficients at $-u-kd$, $0\le k\le M$, are fixed by the coset.
We first use them to test the representative at the frequencies $kd-u$.

\begin{lemma}\label{le:sine}
One can choose $M=M(K)$ so that whenever $Qg=Qf_{u,d}$ and
$\|g\|_1\le K\delta$, there is an integer $1\le k\le M$ with
$\Rea\widehat g(kd-u)>\delta/2$.
\end{lemma}

\begin{proof}
There is an absolute $C_0$ such that
$$
              \sup_{|z|=1}\abs{\sum_{k=1}^M\frac{z^k-z^{-k}}k}\le C_0
$$
for all $M$. To see this, write $z=e^{it}$ with $0<|t|\le\pi$.
The terms up to $\lfloor1/|t|\rfloor$ contribute at most 2 by
$|\sin(kt)|\le k|t|$. With $a=\lfloor1/|t|\rfloor+1\le M$, summation by parts
and $|\sum_{k=a}^b e^{ikt}|\le 2/|1-e^{it}|\le\pi/|t|$ give
$$
 \abs{\sum_{k=a}^M\frac{e^{ikt}}k}
 \le\frac{\pi}{|t|}\left(\frac1M+
 \sum_{k=a}^{M-1}\left(\frac1k-\frac1{k+1}\right)\right)
 =\frac{\pi}{a|t|}\le\pi .
$$
The same bound holds with $-t$, and at $t=0$ the difference vanishes.
Thus one can take $C_0=2+2\pi$.

Choose $M$ with $\sum_{k=1}^M 1/k>2(C_0K+1)$. Pair $g$ with
$z^u\sum_{k=1}^M(z^{kd}-z^{-kd})/k$. The fixed coefficients give
$$
 \abs{\delta\sum_{k=1}^M\frac{1-k/(M+1)}k-
                  \sum_{k=1}^M\frac{\widehat g(kd-u)}k}\le C_0K\delta .
$$
Taking real parts, we obtain
$$
 \sum_{k=1}^M\frac{\Rea\widehat g(kd-u)}k
 \ge\delta\left(\sum_{k=1}^M\frac1k-\frac M{M+1}-C_0K\right)
 >\frac\delta2\sum_{k=1}^M\frac1k .
$$
At least one of the real parts exceeds $\delta/2$, and $kd-u>0$ since $d>u$.
\end{proof}

\subsection{Disjoint negative spectra and a repeated positive frequency}

The two parameters $u,d$ will depend on a word of length $M$. The frequency
$kd-u$ will be independent of the $k$th digit, while each $u+td$ with $0\le t\le M$
will determine the entire word.

\begin{proof}[Proof of Proposition~\ref{pr:common}]
Fix $M$ as in Lemma~\ref{le:sine} and let
$$
 B=Mn,\quad N=2MB+1,\quad
 J=\sum_{i=1}^M N^{i-1},\quad d_0=2+2M(B-1)J .
$$
For each word $v=(v_1,\ldots,v_M)\in\{0,\ldots,B-1\}^M$ choose
$$
             u(v)=1+\sum_{i=1}^M i v_i N^{i-1},\quad
             d(v)=d_0+\sum_{i=1}^M v_i N^{i-1}.
$$
Then $0<u(v)\le 1+M(B-1)J<d_0\le d(v)$. Write $x(v)=Q f_{u(v),d(v)}$.
For each fixed $0\le t\le M$, the integer
\begin{equation}\label{eq:digits}
              u(v)+td(v)=1+td_0+\sum_{i=1}^M(i+t)v_i N^{i-1}
\end{equation}
determines $v$. Indeed the digits $(i+t)v_i$ lie between 0 and
$2M(B-1)<N$, and $i+t$ is positive. The last sum is at most $d_0-2$,
so distinct $t$ give disjoint ranges. Thus the negative spectra in
\eqref{eq:fejer} are pairwise disjoint as $v$ varies, and all cosets
are distinct.

Delete the positive frequencies from each $f_{u(v),d(v)}$. This leaves
a representative $h_v$ supported on the negatives of the integers in
\eqref{eq:digits}, with $\|h_v\|_2\le\delta\sqrt{M+1}$.
For any subfamily, the quotient norm of a linear combination is at most
the $L^1$ norm of the corresponding combination of the $h_v$.
Orthogonality and $m(\T)=1$ give
$$
 \norm{\sum_v a_vx(v)}
 \le\norm{\sum_v a_v h_v}_2
 =\left(\sum_v |a_v|^2\|h_v\|_2^2\right)^{1/2}
 \le\delta\sqrt{M+1}\,\|a\|_2 ,
$$
which proves~\eqref{eq:upper} for any $n$ selected words.

For each $v$ apply Lemma~\ref{le:sine} to $Sx(v)$ and choose one index
$k(v)$ given by the lemma. Some $k$ occurs at least $B^M/M$ times.
For this fixed $k$ the integer
$$
            kd(v)-u(v)=kd_0-1+\sum_{i=1}^M(k-i)v_i N^{i-1}
$$
is independent of $v_k$. It therefore takes at most $B^{M-1}$ values
on the whole family. Among the words with $k(v)=k$, at least $B/M=n$
give a common value $r$. They satisfy \eqref{eq:lower}.
Finally $J\le M N^{M-1}$ and $N=2M^2n+1$, so
$u(v)+M d(v)\lesssim_K n^M$. This bounds the degree in \eqref{eq:fejer}
and the common frequency. The lifting itself can take values of
infinite Fourier support.
\end{proof}

\section{Representatives chosen for a whole tuple}\label{sec:joint}
\subsection{The square function estimate}

We need the following form of Bourgain's estimate~\cite[p.~40]{Bo}.
For each $x\in X^n$ there are representatives $Qg_j=x_j$ such that
\begin{equation}\label{eq:good}
 \int_{\T}|g|\,dm\lesssim R_1(x).
\end{equation}
It gives the cotype two inequality by Minkowski's inequality,
\begin{equation}\label{eq:cotype}
 \left(\sum_j\|x_j\|^2\right)^{1/2}
 \le\left(\sum_j\|g_j\|_1^2\right)^{1/2}
 \le\int_{\T}|g|\,dm\lesssim R_1(x).
\end{equation}
We give the details of~\eqref{eq:good} to separate the estimates for general
liftings from the argument for $\sigma$. We follow Bourgain and Davis
\cite[proof of Theorem~2.1, pp.~510--511]{BD}, as in~\cite[Section~2]{PI},
and supply a scalar proof of the mixed norm estimate needed in their argument.

We will use an analytic factor on the disc. Write $H^2$ for the functions
in $L^2(\T)$ with zero negative coefficients. For $w\in L^1(\T)$ with
$w\ge c>0$ there is $A\in H^2$ with $|A|^2=w$ and $1/A\in H^\infty$.
Indeed, $\log w\in L^1$ and in the open disc we can take
$$
 A(\zeta)=\exp\left(\frac12\int_{\T}\frac{z+\zeta}{z-\zeta}\log w(z)\,dm(z)\right).
$$
Writing $\mathcal P$ for Poisson extension, Jensen's inequality gives
$c\le|A(\zeta)|^2=\exp(\mathcal P(\log w)(\zeta))\le\mathcal P w(\zeta)$.
Consequently $A$ and $1/A$ have bounded radial $L^2$ norms. Parseval's identity
gives square summability of their Taylor coefficients and hence radial $L^2$
convergence. Along a common subsequence the convergence holds almost everywhere,
also for the Poisson means of $\log w$ by their $L^1$ convergence. The boundary
functions are therefore mutual inverses with $|A|^2=w$.

\subsection{A mixed norm estimate for the Fourier projection}

Let $P$ be the orthogonal projection in $L^2(\T)$ onto the frequencies $k\le0$.
The following estimate is the case of~\cite[Corollary~1.4]{BD} needed here,
with the Hilbert transform replaced by $P$.

\begin{lemma}\label{le:mixed}
For a family $V_\omega\in L^2(\T)$ indexed by a finite probability space,
$$
 \left\|\left(\E_\omega |P V_\omega|^{1/2}\right)^2\right\|_2
 \lesssim\|\E_\omega |V_\omega|\|_2 .
$$
\end{lemma}

\begin{proof}
Write $|I|=m(I)$ for an arc, $u_I=|I|^{-1}\int_I u\,dm$ and
$\mathcal M u(z)=\sup_{I\ni z} (|u|)_I$. We first show that
\begin{equation}\label{eq:local}
 (|Pv|^{1/2})_I\lesssim(\|v\|_1/|I|)^{1/2},\quad v\in L^2(\T).
\end{equation}
Take $v\ge0$ and nonzero. The analytic function
$H(\zeta)=\int_{\T}v(z)/(1-\zeta\bar z)\,dm(z)$ has positive real part
and radial $L^2$ limit $\overline{Pv}$. Let $\xi$ be the midpoint of $I$ and
$\zeta_I=(1-|I|)\xi$. The positive harmonic function $\Rea\sqrt H$ dominates
$|H|^{1/2}/\sqrt2$. Apply the Poisson formula on circles tending to the boundary,
using Fatou's lemma along a subsequence with almost everywhere convergence.
Since the Poisson kernel at $\zeta_I$ is bounded below by $c/|I|$ on $I$, we get
$$
 (|Pv|^{1/2})_I\lesssim\Rea\sqrt{H(\zeta_I)}
 \le(\|v\|_1/|I|)^{1/2}.
$$
The lower bound for the kernel follows from $1-|\zeta_I|^2\ge |I|$ and
$|z-\zeta_I|\le(1+\pi)|I|$ on $I$. Splitting the real and imaginary parts
into positive and negative parts proves~\eqref{eq:local}.

Let $b=\E_\omega|V_\omega|$ and $G=\E_\omega |PV_\omega|^{1/2}$. We show that
\begin{equation}\label{eq:osc}
 (|G-G_I|)_I\lesssim(\mathcal M b(z))^{1/2}\quad(z\in I).
\end{equation}
Split $V_\omega$ into its restrictions to $2I$ and the complement, with $2I$
the concentric double capped at $\T$. For the first part,
\eqref{eq:local} and Jensen give
$$
 \left(\E_\omega|P(V_\omega\mathbf{1}_{2I})|^{1/2}\right)_I
 \lesssim\left(\frac1{|I|}\int_{2I} b\,dm\right)^{1/2}.
$$
For the second part let $T_\omega=P(V_\omega\mathbf{1}_{\T\setminus 2I})$.
On $I$ its integral kernel is $1/(1-\bar y u)$ at output $y$ and input $u$,
by taking radial limits away from the support. If
$u\in2^{k+1}I\setminus 2^k I$, $k\ge1$, the difference of the kernels at $y\in I$
and at $\xi$ is bounded by $C|I|/(2^k|I|)^2$. Indeed the numerator after
subtraction has modulus $|y-\xi|$ and both denominators are bounded below
by $c2^k|I|$ on each nonempty annulus. Thus
$$
 \E_\omega|T_\omega(y)-T_\omega(\xi)|
 \lesssim\sum_{k\ge1}2^{-k} b_{2^{k+1}I}\lesssim\mathcal M b(z).
$$
Now $\abs{|a|^{1/2}-|d|^{1/2}}\le|a-d|^{1/2}$. Comparing $G$ first with
the constant $\E_\omega|T_\omega(\xi)|^{1/2}$ and then with its own mean
proves~\eqref{eq:osc}.

For completeness let $D$ denote the maximal operator on the dyadic subarcs
of $\T$, including $\T$ itself. For $\lambda\ge G_{\T}$, the maximal dyadic
arcs in $\{DG>\lambda\}$ have $G_I\le2\lambda$ by their parents. On each
such $I$, the set $\{DG>4\lambda\}$ is covered by disjoint dyadic subarcs
on which the average of $|G-G_I|$ exceeds $2\lambda$. If $I$ contains
a point with $(\mathcal M b)^{1/2}\le\eta\lambda$, their total length is at most
$C\eta |I|$ by~\eqref{eq:osc}. Summing gives
$$
 m\{DG>4\lambda\}\le C\eta\,m\{DG>\lambda\}
 +m\{(\mathcal M b)^{1/2}>\eta\lambda\}.
$$
Multiply by $4\lambda^3$ and integrate from $G_{\T}$ to $L>G_{\T}$.
The left side equals $4^{-4}$ times the fourth moment integral for $DG$
between $4G_{\T}$ and $4L$. Taking $4^4 C\eta<1/2$, absorbing the term up
to $L$ and letting $L\to\infty$ yields
$$
 \|G\|_4^4\le\|DG\|_4^4\lesssim (G_{\T})^4+\|\mathcal M b\|_2^2.
$$
Here $G\le DG$ almost everywhere by differentiation. By~\eqref{eq:local}
on $\T$, $G_{\T}\lesssim\|b\|_1^{1/2}$. Finally
$m\{\mathcal M b>t\}\le(6/t)\int_{\{b>t/2\}} b\,dm$.
Indeed any compact subset of the level set has a finite cover by arcs
of average greater than $t$. Selecting disjoint arcs in decreasing order of
length, discarding those meeting a selected arc, covers the set by their triples.
On each selected arc the integral over $\{b>t/2\}$ exceeds $t|I|/2$.
Integrating the distribution bound against $2t\,dt$ gives
$\|\mathcal M b\|_2^2\lesssim\|b\|_2^2$, as needed.
\end{proof}

\subsection{Lifting a Rademacher sum}

\begin{proof}[Proof of~\eqref{eq:good}]
Set $D_0=R_1(x)$. If $D_0=0$, take all $g_j=0$. Otherwise, for each sign
vector choose $F_\eps$ representing $\sum_j\eps_jx_j$ with
$\|F_\eps\|_1\le2\|\sum_j\eps_jx_j\|$, choosing zero for a zero sum.
Let $b=\E|F_\eps|$, so $\int b\,dm\le2D_0$. Use the factor above with
$|A|^2=b+D_0$. Then $V_\eps=F_\eps/A$ belongs to $L^2$ because
$|F_\eps|\le 2^n b$ and $b^2/(b+D_0)\le b$. Define
$$
 f_j=\E(\eps_j F_\eps),\quad a_j=P(f_j/A),\quad g_j=Aa_j .
$$
By sign orthogonality $Qf_j=x_j$. Also $f_j-g_j=A(I-P)(f_j/A)\in H^1_0$. Indeed, the
factors have nonnegative and strictly positive frequencies, respectively,
and $L^2$ polynomial approximation gives convergence of the products in $L^1$.

The difference $F_\eps-\sum_j\eps_j f_j$ belongs to $H^1_0$. Multiplication
by $1/A\in H^\infty$ preserves this space by analytic polynomial approximation
of the difference in $L^1$. The product also belongs to $L^2$, and therefore
$$
 PV_\eps=\sum_j\eps_j a_j .
$$
For complex numbers $c_j$ let $Z=\sum_j\eps_j c_j$ and $d^2=\sum_j|c_j|^2$.
In the fourth moment only paired indices survive, so
$\E|Z|^4\le3d^4$. H\"older's inequality gives
$d^2=\E|Z|^2\le(\E|Z|^{1/2})^{4/7}(\E|Z|^4)^{3/7}$, whence
$d\lesssim(\E|Z|^{1/2})^2$. Applying this pointwise and using
Lemma~\ref{le:mixed} gives
$$
 \||a|\|_2\lesssim\|\E |V_\eps|\|_2
 =\left(\int_{\T}\frac{b^2}{b+D_0}\,dm\right)^{1/2}\le\sqrt{2D_0}.
$$
Consequently $\int_{\T}|g|\,dm\le\|A\|_2\||a|\|_2\lesssim D_0$.
\end{proof}

\section{Maximal sums, weak norms and series}\label{sec:consequences}
\subsection{Cotype and the maximum over signs}

\begin{proof}[Proof of \eqref{eq:maximum}]
Cauchy--Schwarz and~\eqref{eq:cotype} give
$$
 R_\infty(Sx)\le K\sum_j\|x_j\|
       \lesssim K\sqrt n\,R_1(x)\le C K\sqrt n\,R_\infty(x).
$$
For the tuple in Proposition~\ref{pr:common} even the sum with all signs
positive satisfies
\begin{equation}\label{eq:allplus}
             \norm{\sum_{j=1}^n Sx_j}_1
          \ge \Rea\sum_{j=1}^n\widehat{Sx_j}(r)>n\delta/2 .
\end{equation}
Since $R_\infty(x)\le\delta\sqrt{(M+1)n}$ by~\eqref{eq:upper}, this gives
the lower bound with $c_K=1/(2\sqrt{M+1})$.
\end{proof}

\subsection{Two weak exponents}

\begin{proof}[Proof of Theorem~\ref{th:weak}]
Define $\alpha=(1/p-1/2)_+$ and $1/t=\alpha$.
We first show
\begin{equation}\label{eq:diag}
                \|(\|x_j\|)_j\|_{\ell^t_n}\lesssim w_p(x) .
\end{equation}
For $p\ge2$ this follows from $t=\infty$ and Hahn--Banach.
For $p<2$, apply \eqref{eq:cotype} to $(a_j x_j)_j$ and estimate
each signed sum by duality. With $p'$ the conjugate exponent,
$$
 \left(\sum_j |a_j|^2\|x_j\|^2\right)^{1/2}
       \lesssim R_1((a_jx_j)_j)\le \|a\|_{\ell^{p'}_n}w_p(x).
$$
The supremum of the left side over $\|a\|_{\ell^{p'}_n}\le1$ equals
$\|(\|x_j\|)_j\|_{\ell^t_n}$, since $1/2=1/p'+1/t$.
For nonzero tuples and $1<p<2$, equality in H\"older is obtained by taking $|a_j|^{p'}$
proportional to $\|x_j\|^t$, and for $p=1$ take all $a_j=1$.
This proves \eqref{eq:diag}. Consequently
$$
 w_s(Sx)\le K\|(\|x_j\|)_j\|_{\ell^s_n}
      \lesssim K n^{(1/s-\alpha)_+}w_p(x).
$$

For the reverse bound use Proposition~\ref{pr:common}.
By \eqref{eq:upper} the adjoint of the map $a\mapsto\sum_j a_jx_j$
from $\ell^2_n$ to $X$ has norm at most $\sqrt{M+1}\,\delta$. Thus
$$
          w_p(x)\le n^\alpha\sqrt{M+1}\,\delta,\quad
          w_s(Sx)\ge n^{1/s}\delta/2 ,
$$
the latter by the single Fourier functional in \eqref{eq:lower}.
This suffices when $1/s\ge\alpha$. Otherwise take a tuple with a
single nonzero entry and use $\|Sx_1\|_1\ge\|x_1\|$.
\end{proof}

For any complex Banach space, $R_\infty(x)\le w_1(x)\le(\pi/2)R_\infty(x)$.
Indeed, for a scalar tuple $(c_j)$ the mean over $t$ of
$\sum_j|\Rea(e^{it}c_j)|$ is $(2/\pi)\sum_j |c_j|$.
Choose a phase at least as good as this mean and then choose the real signs.
This explains why the weak estimate with $p=s=1$ gives the same order
as the maximum.

\subsection{A series with unbounded lifted partial sums}

\begin{proof}[Proof of Theorem~\ref{th:series}]
If $S(0)\ne0$, take the zero series. Assume henceforth $S(0)=0$. If there is no bound
$\|Sx\|_1\le K\|x\|$ on any neighborhood of the origin, for each $j\ge1$
choose $0<\|x_j\|\le2^{-j}$ with $\|Sx_j\|_1>2^{3j}\|x_j\|$.
Use $\lceil j/\|Sx_j\|_1\rceil$ copies of $x_j$ in the $j$th block.
The sum of the norms in this block is at most $2^{-j}+j2^{-3j}$,
but the norm of its lifted sum is at least $j$.

In the remaining case choose $K$ and $\delta_0>0$ such that
$\|Sx\|_1\le K\|x\|$ whenever $\|x\|\le\delta_0$.
Set $n_j=4^j$ and $\delta_j=j/n_j$, starting with $j$ so large that
$\delta_j\le\delta_0$. Use Proposition~\ref{pr:common} with $n_j,\delta_j$
to make the $j$th block. By \eqref{eq:upper} any sum within the block
with coefficients of modulus at most one has norm at most
$\sqrt{M+1}\,j2^{-j}$. These bounds are summable in $j$, so the concatenated
series converges unconditionally by the Cauchy criterion. By~\eqref{eq:allplus}
the norm of the lifted sum of the $j$th block exceeds $j/2$.
In both cases boundedness of the lifted partial sums would bound all
differences of two such sums, a contradiction.
\end{proof}

In particular the lifted series cannot converge weakly, since a weakly
convergent sequence of partial sums is norm bounded.

For comparison, each unconditionally convergent series in $X$ admits a choice
of representatives forming an unconditionally convergent series in $L^1$.
Indeed, choose successive cutoffs $N_j\uparrow\infty$ so that every finite
signed sum beyond $N_j$ has norm at most $2^{-j}$. This follows from the
unconditional Cauchy criterion by separating the two signs. Apply Bourgain's
theorem~\eqref{eq:bourgain} on each block $(N_j,N_{j+1}]$. Signed sums on
subsets have the same bound $C2^{-j}$ by averaging over the missing signs.
Summing over the blocks proves the assertion, with arbitrary choices on the
initial segment. Theorem~\ref{th:series} excludes a single rule valid for
all series. The random convergence assertion in~\cite[Remark~14(ii)]{PI}
concerns almost every choice of signs for $\sigma$.

\section{The first moment of the minimum-norm lifting}\label{sec:mean}
\subsection{Existence and uniqueness}

Here is a proof of the minimum-norm property recalled in~\cite[p.~3]{Bo}.
Fix $Qf=x$ and take $h_l\in H^1_0$ with $\|f+h_l\|_1\to\|x\|$. The $h_l$
are bounded in $L^1$. By the factor construction in Section~\ref{sec:joint},
write $h_l=A_l B_l$ with $|A_l|^2=1+|h_l|$ and $B_l=h_l/A_l$.
The two factors are bounded in $H^2$ since $|B_l|^2\le |h_l|$, and $B_l$
has zero constant term since $1/A_l\in H^\infty$. Passing to a subsequence,
let $A,B$ be their weak limits in $H^2$. Then $h=AB\in H^1_0$. At each
frequency the coefficient of $h_l$ is a finite convolution of the coefficients
of $A_l,B_l$, so it tends to that of $h$. For each fixed Fej\'er kernel $F_N$
from~\eqref{eq:fejer}, $F_N*(f+h_l)$ therefore converges uniformly to
$F_N*(f+h)$. Contractivity gives $\|F_N*(f+h)\|_1\le\|x\|$ and $L^1$
convergence as $N\to\infty$ proves minimality.

For a minimum representative $f$ of $x$, Hahn--Banach gives $u\in H^\infty$,
$\|u\|_\infty\le1$, with $\int_{\T} uf\,dm=\|x\|$.
The nonnegative difference $|f|-\Rea(uf)$ has integral zero, so $uf=|f|$
almost everywhere. For $x=0$ take $u=0$. If $g$ is another minimum
representative, the same $u$ satisfies $ug=|g|$. Then
$u(f-g)=|f|-|g|$ is real and belongs to $H^1_0$, hence vanishes.
Where $u=0$ both representatives vanish, and elsewhere they agree.
This proves uniqueness and also gives $\sigma(cx)=c\sigma x$ for $c\in\C$.

\subsection{Comparison with other representatives}

For the upper moment bound we use the following result
of~\cite[Theorem~1 and Corollary~3]{PI}.
We include its proof, following the second argument in~\cite[Section~4]{PI}
for the analytic inequality. This also makes explicit which part of
Theorem~\ref{th:strong} uses that manuscript.

\begin{proposition}[{\cite{PI}}]\label{pr:mean}
For $f_j=\sigma x_j$ and any representatives $Qg_j=x_j$,
\begin{equation}\label{eq:comparison}
 \int_{\T}\left(\sum_j |f_j|^2\right)^{1/2}\,dm
       \lesssim \int_{\T}\left(\sum_j |g_j|^2\right)^{1/2}\,dm .
\end{equation}
In particular the left side is at most $C R_1(x)$.
\end{proposition}

To explain the role of minimality, choose $u_j\in H^\infty$ with
$\|u_j\|_\infty\le1$ and $\int u_j f_j\,dm=\|x_j\|$ by Hahn--Banach.
Equality with $\|f_j\|_1$ implies $u_j f_j=|f_j|$ almost everywhere.
Thus
$$
         h_j=u_j(f_j-g_j)=|f_j|-u_jg_j\in H^1_0 .
$$
Here multiplication by $H^\infty$ preserves $H^1_0$, as follows by
approximating $f_j-g_j$ in $L^1$ by analytic polynomials with zero
constant term. At each point the vector $h=(h_j)_j$ lies within
Euclidean distance $|g|$ of the positive orthant. This leads to the
inequality used in~\cite[Theorem~2]{PI}.

\begin{lemma}[{\cite{PI}}]\label{le:cone}
For $h_1,\ldots,h_n\in H^1_0$ one has
$$
       \int_{\T}|h|\,dm
          \le 2(1+\sqrt2)^4 \int_{\T}\dist(h,[0,\infty)^n)\,dm .
$$
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{pr:mean} from Lemma~\ref{le:cone}]
For the vector constructed above,
$$
 \int_{\T}|f|\,dm\le\int_{\T}(|h|+|g|)\,dm
 \le\left(1+2(1+\sqrt2)^4\right)\int_{\T}|g|\,dm.
$$
Taking the $g_j$ of~\eqref{eq:good} proves the last assertion.
\end{proof}

\subsection{The analytic inequality}

\begin{proof}[Proof of Lemma~\ref{le:cone}]
Let $\lambda=1+\sqrt2$. For $\tau>0$ and $\zeta=x+iy$, define
$$
 r=(x^2+y^2+\tau^2)^{1/2},\quad b=(y^2+\tau^2)^{1/2},
 \quad a_\tau(\zeta)=r-x+b .
$$
The function $a=a_\tau$ satisfies
\begin{equation}\label{eq:scalar}
 \Delta a\ge 1/r,\quad |\nabla a|\le\lambda,\quad
 a\Delta a+|\nabla a|^2\ge1,\quad 0<a\le\lambda r.
\end{equation}
Indeed $\Delta r=1/r+\tau^2/r^3$, $\Delta b=\tau^2/b^3$,
$|\nabla(b-x)|\le\sqrt2$, and $b-x\le\sqrt2\,r$.
Since $a\ge b$ and $|\partial_y a|\ge |y|/b$, the third inequality
follows from $(\tau^2+y^2)/b^2=1$. Also
\begin{equation}\label{eq:distance}
                a_\tau(\zeta)\le\lambda\dist(\zeta,[0,\infty))+2\tau .
\end{equation}
For $\tau=0$ use $|\zeta|-x\le |y|$ if $x\ge0$ and
$|x|+|y|\le\sqrt2|\zeta|$ otherwise. Each square root increases
by at most $\tau$.

Extend the $h_j$ analytically to the disc. Write
$$
 a_j=a_\tau(h_j),\quad r_j=(|h_j|^2+\tau^2)^{1/2},\quad
 G=\left(\sum_j a_j^2\right)^{1/2},\quad
 W=\left(\sum_j r_j^2\right)^{1/2},\quad v=\nabla G .
$$
Set $P=\sum_j a_j\Delta a_j$ and $Z=\sum_j|\nabla a_j-a_jv/G|^2$.
Since $v=\sum_j a_j\nabla a_j/G$, expanding gives
$Z=\sum_j|\nabla a_j|^2-|v|^2$. For holomorphic $h_j$ the Laplacian and the
squared gradient in \eqref{eq:scalar} acquire a factor $|h_j'|^2$.
In particular, with $L=\sum_j |h_j'|^2$,
$$
      G\Delta G=P+Z,\quad L\le P+Z+|v|^2,\quad G\le\lambda W .
$$
To estimate $|v|^2$, write $a_jv/G$ as the difference between
$\nabla a_j$ and $\nabla a_j-a_jv/G$. Squaring, multiplying by
$a_j/r_j$ and summing gives
$$
 \frac{|v|^2}{G^2}\sum_j\frac{a_j^3}{r_j}
    \le 2\lambda^2 P+2\lambda Z ,
$$
since $|\nabla a_j|^2/r_j\le\lambda^2|h_j'|^2/r_j\le\lambda^2\Delta a_j$.
By H\"older, $G^2\le(\sum_j a_j^3/r_j)^{2/3}W^{2/3}$. Therefore
$$
 \frac{G}{W}L\le\lambda(P+Z)+2\lambda^2P+2\lambda Z
          \le\lambda^3 G\Delta G ,
$$
where $\lambda+2\lambda^2=\lambda^3$ and $3\lambda\le\lambda^3$.
Dividing by $G>0$ gives $L/W\le\lambda^3\Delta G$.
As $W\Delta W+|\nabla W|^2=2L$, the function $2\lambda^3 G-W$
is subharmonic. Its value at zero is $(4\lambda^3-1)\tau\sqrt n>0$.

Take circle means at radius $\rho<1$, with $h_\rho(z)=h(\rho z)$.
Using \eqref{eq:distance} yields
$$
 \int_{\T}|h_\rho|\,dm
 \le 2\lambda^4\int_{\T}\dist(h_\rho,[0,\infty)^n)\,dm
                  +4\lambda^3\tau\sqrt n .
$$
First let $\tau$ decrease to zero. Then let $\rho$ tend to one,
using $L^1$ convergence of each Poisson extension to its boundary function.
For fixed $n$ this implies vector $L^1$ convergence, and the norm and the
distance to the orthant are both $1$-Lipschitz.
\end{proof}

\section{Rademacher moments}\label{sec:moments}
\subsection{A tuple for all moment orders}

As the moment order grows, only a small fraction of the sign choices
are needed for the lower bound. We use the same tuple for every order.

\begin{lemma}\label{le:blocks}
Let $a_j\ge a>0$ for $1\le j\le n$. Then
$$
        \left\|\sum_{j=1}^n\eps_j a_j\right\|_{L^s(\eps)}
                  \gtrsim a\sqrt{n\min(s,n)}
                    \quad(1\le s\le\infty).
$$
\end{lemma}

\begin{proof}
For $1\le s\le n$, let $k=\lfloor s\rfloor$ and divide the indices
into $k$ groups whose sizes differ by at most one. In a group $I$ let
$Z_I=\sum_{j\in I}\eps_j a_j$ and $b_I^2=\sum_{j\in I}a_j^2$.
Then $\E Z_I^4\le3b_I^4$. The contribution of $|Z_I|<b_I/2$
to the second moment is at most $b_I^2/4$. Applying Cauchy--Schwarz
to the remaining part and using symmetry gives
$\Prob(Z_I\ge b_I/2)\ge3/32$.
With probability at least $(3/32)^k$ all these events occur.
Since $|I|\ge n/(2k)$, on their intersection
$$
                  \sum_j\eps_j a_j\ge\frac{a}{2\sqrt2}\sqrt{kn}.
$$
Take the $s$-th root of the probability and use $s/2\le k\le s$.
For $n\le s<\infty$ use the event that every sign is positive.
Its probability $2^{-n}$ contributes a factor at least $1/2$ after
taking the $s$-th root. For $s=\infty$ the same signs give at least $na$.
\end{proof}

For any lifting bounded with constant $K$, apply Lemma~\ref{le:blocks}
to $a_j=\Rea\widehat{Sx_j}(r)$ from Proposition~\ref{pr:common}.
The $L^1$ norm of each sum dominates the absolute value of this
real Fourier coordinate. Since $R_s(x)\le R_\infty(x)$, we obtain
\begin{equation}\label{eq:every}
           K_s(S,n)\gtrsim_K\sqrt{\min(s,n)}
                \quad(1\le s\le\infty).
\end{equation}

\subsection{The upper bound for minimum representatives}

\begin{proof}[Proof of \eqref{eq:moments}]
The lower bound follows from \eqref{eq:every}. To see the upper
bound for finite $s$, first take complex scalars $c_j$ with
$\sum |c_j|^2=1$. For $Z=\sum\eps_j c_j$ the real and imaginary parts
have exponential moments at $t\in\R$ bounded by $\exp(t^2/2)$, by
independence and $\cosh u\le e^{u^2/2}$. Thus
$\Prob(|Z|>v)\le4e^{-v^2/4}$ for $v>0$, by applying the exponential Markov
inequality at $t=v/\sqrt2$ to both signs of each part.
In particular $\E e^{|Z|^2/8}\le 1+\int_1^\infty 4u^{-2}\,du=5$.
Maximizing $v^s e^{-v^2/8}$ gives $\|Z\|_{L^s(\eps)}\lesssim\sqrt s$.
By homogeneity, Minkowski's inequality and Proposition~\ref{pr:mean},
$$
 R_s(\sigma x)\lesssim
      \sqrt s\int_{\T}\left(\sum_j|\sigma x_j|^2\right)^{1/2}\,dm
        \lesssim\sqrt s\,R_1(x)\le\sqrt s\,R_s(x).
$$
On the other hand, \eqref{eq:cotype} gives
$R_s(\sigma x)\le\sum_j\|x_j\|\lesssim\sqrt n\,R_s(x)$
for every $1\le s\le\infty$. Taking the better estimate proves the result.
\end{proof}

\subsection{A bounded lifting with large first moments}

The first moment in Proposition~\ref{pr:mean} depends on the choice
of representatives. In fact a bounded homogeneous lifting may have
$K_s(S,n)\sim\sqrt n$ simultaneously for all $1\le s\le\infty$.

To see this, choose disjoint open arcs $I_j$ with centers $\zeta_j$
for $j\ge1$. Outside $I_j$, $|1-\bar\zeta_j z|$ has a positive lower bound. Thus
$F_l(\bar\zeta_j z)\le 4/((l+1)|1-\bar\zeta_j z|^2)$ tends to zero uniformly
there as $l\to\infty$. Choose $m_j$
so that
$$
 u_j(z)=z^{m_j+1} F_{m_j}(\bar\zeta_j z)
     \quad\text{satisfies}\quad \int_{I_j}|u_j|\,dm\ge7/8 .
$$
Then $u_j\in H^1_0$ and $\|u_j\|_1=1$.
For $y_j=Q(z^{-j})$ set
$S(cy_j)=c(z^{-j}+u_j)$ for $c\in\C$, and take $S=\sigma$
off these lines. The lines are distinct by their negative spectra,
and $\|y_j\|=1$ by the pairing with $z^j$. Thus $S$ is well defined
and bounded with constant 2. It is homogeneous since $\sigma$ is
homogeneous by uniqueness.

For any signs, integration on the disjoint arcs gives
$$
 \norm{\sum_{j=1}^n\eps_j u_j}_1
 \ge \sum_{j=1}^n\left(\int_{I_j}|u_j|\,dm-
                       \int_{\T\setminus I_j}|u_j|\,dm\right)
 \ge 3n/4 .
$$
The $L^1$ norm of the sum of the $z^{-j}$ with signs is at most
$\sqrt n$ by orthogonality. This bounds $R_\infty(y)$ and gives
$R_s(Sy)\ge R_1(Sy)\ge 3n/4-\sqrt n$ for every $s$. For $n\ge16$ this is
at least $n/2$. For smaller $n$ use $R_s(Sy)\ge R_s(y)$ by contractivity.
Conversely, for every tuple $x$,
$R_s(Sx)\le2\sum_j\|x_j\|\lesssim\sqrt n R_s(x)$ by~\eqref{eq:cotype}.
This proves the asserted growth uniformly in $s$.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}